\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=25mm,vmargin=24mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,fancyhdr,microtype}
\definecolor{sea}{HTML}{00685F}
\usepackage[colorlinks,allcolors=sea,pdfauthor={Zhongpai Gao},pdftitle={The Height of Orthogonal Lifts of Cyclic Shifts}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{cor}[lemma]{Corollary}
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathcal P}
\newcommand{\pp}{\mathfrak p}
\newcommand{\vv}{\mathfrak v}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\gr}{\operatorname{graph}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Nm}{\mathrm N}
\newcommand{\op}{\mathrm{op}}
\title{\bfseries The Height of Orthogonal Lifts of Cyclic Shifts}
\author{Zhongpai Gao}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How small can a matrix be if it moves coordinates cyclically at some primes,
fixes them at others, and is close to the identity over the reals?
Let \(n\ge3\) be odd. Choose \(t\) primes coprime to \(2n\) that
split in a real quadratic field of discriminant \(\Delta\).
Above each prime prescribe either a full cycle and its inverse or two
identity maps. Write \(P\) and \(Q\) for the products of the prime powers
in these two groups, respectively.

The least logarithmic height of the graph of such a matrix has leading term
\[
 (n-1)\max\left\{\tfrac12\log(PQ/\delta),\ \log(Q/\delta)\right\},
\]
where \(\delta\) is the allowed distance to the identity at both real
embeddings and \(P>1\). The formula holds for a fixed set of primes as
the depths or the required precision grow. Orthogonal circulant matrices
attain the same leading term as arbitrary matrices. When \(Q/\delta\ge P\)
the error is \(O_n(\log(2\Delta)+\log(2+t))\), effectively and uniformly
in the primes, their depths and the real precision. We also give an
effective estimate for a common shift up to sign.
\end{abstract}

\section{Two costs of a lift}
Consider a \(3\times3\) matrix over \(\QQ(\sqrt2)\). At one prime over
\(7\) it must cycle the coordinates and at the other it must cycle them
backwards, both to depth \(d\). At both primes over \(17\) it must equal
the identity to depth \(e\). Require also that it be within \(1/10\) of
the identity in both real embeddings. For an orthogonal matrix, measuring
graph height amounts to counting how sparse the integral inputs with
integral outputs must be. Put \(a=d\log7\) and \(b=e\log17+\log10\).
As \(a+b\) grows, the least height is
\[
 \begin{cases}
 a+b+o(a+b) & b<a,\\
 2b+O(1) & b\ge a.
 \end{cases}
\]
Why does the coefficient of \(b\) change from one to two?
Every integral input-output pair \(x,y\) has \(y-x\) divisible
by \(17^e\). Two independent differences must survive, since the
cycle at \(7\) moves a plane. Once these two differences cost more than
the average imposed by all the congruences, they determine the answer.

\subsection{The problem}
Let \(K\) be a real quadratic field with ring of integers \(\OO\),
discriminant \(\Delta\), and conjugation \(x\mapsto\bar x\).
Fix odd \(n\ge3\), put \(r=n-1\), and write \(Se_j=e_{j+1}\) on
indices modulo \(n\). At each of \(t\) distinct split primes
\(p\nmid 2n\) choose a prime \(\pp\mid p\), a depth \(d_p\ge1\)
and a shift \(q_p\), either zero or a unit modulo \(n\). Call a prime active if its shift is nonzero.
A lift is a matrix \(A\in M_n(K)\) integral at the selected places with
\begin{equation}\label{local}
 A\equiv S^{q_p}\pmod{\pp^{d_p}},\qquad
 A\equiv S^{-q_p}\pmod{\bar\pp^{d_p}}.
\end{equation}
Denominators at all other places are allowed and counted.
In the Euclidean operator norm require, for \(0<\delta\le1\),
\begin{equation}\label{real}
 \|\sigma A-I\|_{\op}\le\delta\qquad(\sigma:K\hookrightarrow\RR).
\end{equation}
Set
\[
 P=\prod_{q_p\ne0}p^{d_p}>1,\quad Q=\prod_{q_p=0}p^{d_p},\;
 a=\log P,\ b=\log(Q/\delta),\quad
 H=a+b,\ L=\max\{H/2,b\}.
\]
If every shift is zero the identity itself works for every depth.

For an \(n\)-plane \(W\subset K^{2n}\), take the integral points
\(L_W=W\cap\OO^{2n}\) in the orthogonal sum of the two real embeddings.
Our normalization of logarithmic height is
\begin{equation}\label{height}
 h(W)=\tfrac12\log\covol(L_W)-\tfrac n4\log\Delta .
\end{equation}
This convention counts all integral points, even if the columns used to
present \(W\) span only a proper sublattice. We take \(W=\gr A\).
Equivalently one can prescribe the reductions of \(L_W\) locally as
the graphs in \eqref{local}. Projection to the first \(n\) coordinates
is then onto modulo each selected prime, hence an isomorphism locally
on the free rank \(n\) module and over \(K\).

Write \(h_{\rm all}\) for the infimum under \eqref{local}--\eqref{real}.
Write \(h_{\rm orth}\) for the infimum with the extra requirements
\begin{equation}\label{structured}
 AS=SA,\qquad A\one=\one,\qquad
 \bar A=A^{\mathsf T}=A^{-1},\qquad \one=(1,\ldots,1)^{\mathsf T}.
\end{equation}
Commuting with \(S\) means that each column is the cyclic shift of the
previous one. Such matrices commute with one another.

\begin{thm}[Fixed set of primes]\label{main}
Fix \(K,n\) and a finite set of allowed primes. As \(H\to\infty\),
uniformly over the chosen subset, shifts, depths and real precision,
\[
 h_{\rm all}=rL+o(H),\qquad h_{\rm orth}=rL+o(H).
\]
The proof in the range \(b<a\) uses the many-place Roth theorem and
gives no general effective rate there.
\end{thm}

For an orthogonal lift the answer can be stated entirely in terms of
denominators. Put
\[
 J(A)=[\OO^n:\{x\in\OO^n:Ax\in\OO^n\}].
\]
The graph map multiplies all \(2n\) real lengths along singular directions
by \(\sqrt2\), and \(\covol(\OO^n)=\Delta^{n/2}\). Thus
\begin{equation}\label{den}
 2h(\gr A)=n\log 2+\log J(A).
\end{equation}
For \(Q=1\) and fixed precision, the smallest index under
\eqref{structured} is \(P^{n-1+o(1)}\) with fixed prime support.
The index measures the total restriction on inputs. A common denominator
of the entries measures something different.

\subsection{What can be estimated uniformly?}
Group the nonzero shifts into pairs \(\{q,-q\}\). Write \(P_*\)
for the largest product of prime powers belonging to one pair.
Let \(F_n=\log(2\Delta)+\log(2+t)\). All constants with subscript
\(n\) in the effective estimates are computable from \(n\) alone.

\begin{thm}[Varying primes and fields]\label{effective}
For all the data above, each of \(h_{\rm all},h_{\rm orth}\) satisfies
\begin{equation}\label{bound}
 |h-rL|\le r\,\min\{(a-b)_+/2,\ (H-\log P_*)/2\}+O_n(F_n),
 \qquad x_+=\max(x,0).
\end{equation}
Two cases are worth recording.
\begin{enumerate}
\item If \(Q/\delta\ge P\), then \(h=r\log(Q/\delta)+O_n(F_n)\).
\item If \(Q=1\) and every shift agrees up to sign, then
\[
 \tfrac r2\log P-O_n(F_n)\le h
 \le\tfrac r2\log P+r\log(1/\delta)+O_n(F_n).
\]
This includes all nonzero shifts for \(n=3\).
\end{enumerate}
\end{thm}

For instance take \(Q=\delta=1\) with a common shift up to sign.
Let \(J_{\min}\) denote the least index in \eqref{den} among lifts
satisfying \eqref{structured}. Combining \eqref{den} and
Theorem~\ref{effective} gives
\[
 \log J_{\min}=(n-1)\log P+O_n(\log(2\Delta)+\log(2+t)).
\]
Thus the ratio of \(J_{\min}\) to \(P^{n-1}\) and its reciprocal
are bounded by fixed powers of \(2\Delta(2+t)\), even when the
chosen primes change. The real restriction is still \(\delta=1\).

When several distinct pairs carry comparable mass, \eqref{bound}
can have an error of order \(H\). Equation~\eqref{certificate} gives a
computable alternative in terms of one shortest vector. Section~\ref{sec:separate}
applies the uniform result to a family of lifts, each moving coordinates
at just one selected prime.

\paragraph{Related work.}
Gorodnik and Nevo \cite{GN} study lifting integral points on homogeneous
varieties. Kamber and Varj\'u \cite{KV} give worst-case bounds for
lifting residue classes in \(\mathrm{SL}_n\) using the norm of an
integral matrix. Fan and Li \cite[Proposition 6.1]{FL} give effective
weak approximation for binary orthogonal groups by controlling the
heights of two reflecting vectors. This is particularly relevant when
\(n=3\), since the moving space is then a plane. Here the local data are restricted to translations,
the rational matrix may have denominators elsewhere, and the cost
is the height of its graph. Finite-field orthogonal circulants have
also been studied in their own right \cite{circ}.

The fixed-support estimate for a single Fourier quotient uses the
classical many-place Roth theorem \cite{Vojta}. The general connection
between varying local conditions and successive minima appears in the
parametric subspace theorem of Evertse and Ferretti \cite{EF}.
Recent work of OpenAI \cite{OA} treats approximation to targets on
the projective line, and Chen \cite{Chen} studies higher-rank filtrations
and lattices defined by products of primes in moving intervals.
Our question is how to realize the cost of the local conditions by
one orthogonal graph. The construction must maintain invertibility at
each chosen prime and proximity to the identity at both real places.
We use neither a moving-prime asymptotic from those works nor an
assumption on zeros of \(L\)-functions.

\section{A lattice that counts real precision}\label{sec:lattice}
Put \(M=PQ\). Let \(U\) be the subspace of vectors with coordinate sum
zero, and \(U_{\OO}=U\cap\OO^n\). For each selected place \(\vv\mid p\)
let \(P_\vv\) be the shift in \eqref{local}. Use the lattice
\[
 \Lambda=\{(x,y)\in U_{\OO}^2:y\equiv P_\vv x\bmod\vv^{d_p}
                    \text{ for every selected }\vv\}.
\]
We measure a vector by the length of
\begin{equation}\label{weighted}
       (x,(y-x)/\delta)
\end{equation}
in the two real embeddings together. Thus a short vector has a small
difference as well as a small input. Let \(s=4r\), and write
\(\lambda=\lambda_1\le\cdots\le\lambda_s\) for the successive minima,
the least radii containing \(i\) real-linearly independent vectors.
The following bounds explain why a single shortest-vector calculation
is useful.

\begin{lemma}\label{last}
In the metric \eqref{weighted},
\[
 \covol(\Lambda)=n^2\Delta^r e^{2rH},\qquad
 \lambda_s\ll_n \Delta^r e^H/\lambda .
\]
\end{lemma}
\begin{proof}
The basis \(e_j-e_0\), \(1\le j<n\), has Gram determinant \(n\).
Hence the two embeddings give \(U_{\OO}\) covolume
\(n\Delta^{r/2}\). Each pair of places at \(p\) imposes index
\(p^{2rd_p}\) by the Chinese remainder theorem, since we can prescribe
the errors using \(y\) alone. The change of metric contributes
\(\delta^{-2r}\).

For two lattice vectors the pairing \(x\cdot x'-y\cdot y'\)
belongs to \(M\OO\), since every shift preserves dot products.
If nonzero, its two real values have product of absolute value at least
\(M^2\). At either embedding its absolute value is at most
\(3\delta TT'\) for lengths \(T,T'\), by writing \(y=x+(y-x)\).
The pairing summed over the embeddings is nondegenerate on the real
space. Subspaces of dimensions \(i\) and \(s+1-i\) cannot be mutually
orthogonal for this pairing. Thus
\[
 \lambda_i\lambda_{s+1-i}\ge e^H/3.
\]
Minkowski's second theorem gives
\(\prod_i\lambda_i\le c_s\covol(\Lambda)\), where
\(c_s=2^s/\operatorname{vol}(B_s)\) for the Euclidean unit ball.
Divide by the bounds for the \(2r-1\) interior pairs.
\end{proof}

\begin{lemma}\label{lower}
For every lift satisfying \eqref{real},
\[
 h(\gr A)\ge rb,\qquad
 h(\gr A)\ge r\log\lambda-O_n(\log(2\Delta)).
\]
\end{lemma}
\begin{proof}
At an active place \(S^{q_p}\) fixes only constant vectors since
\(q_p\) is a unit modulo \(n\). Thus some minor of order \(r\)
of \(A-I\) is nonzero modulo that place and hence over \(K\). Choose \(r\) independent rows of \(A-I\), then complete
them by one coordinate row. On the graph this amounts to reading \(r\)
coordinates of \(y-x\) and one of \(x\). The image of \(L_W\) lies in
\((Q\OO)^r\oplus\OO\), of covolume \(Q^{2r}\Delta^{n/2}\).
By \eqref{real} the map has volume factor at most \(\delta^r\) at
each embedding, by the row form of Hadamard's inequality. This proves
the first claim. Without \eqref{real} one can use \(\sqrt2\) in place
of \(\delta\).

For the second, apply \(nI-\one\one^{\mathsf T}\) to both halves of
an integral graph vector. The result lies in \(\Lambda\), with weighted
length at most \(\sqrt2 n\) times the original length by \eqref{real}.
The kernel inside the graph has real dimension at most two, since the
input is constant in each embedding. At least \(2r\) successive minima
of \(L_W\) are therefore at least \(\lambda/(\sqrt2 n)\).
Every nonzero integral vector has length at least one by the norm of
a nonzero coordinate. Apply Minkowski's second theorem to \(L_W\)
and use \eqref{height}.
\end{proof}

At \(\delta=1\) the two theorems remain true if we drop the real
restriction altogether. For the lower bound the preceding projection
then costs at most \(\sqrt3 n\), since
\(\|x\|^2+\|y-x\|^2\le3(\|x\|^2+\|y\|^2)\).
The first bound loses at most \(r\log\sqrt2\). The same construction
still supplies the upper bound.

\section{Building one matrix from a short pair}
We need a pair whose shifts span the input space after reduction at
\emph{every} prescribed prime. Fixing the input modulo all primes at once
could cost a factor \(\prod_{p\mid M}p\) in length. We instead avoid the
zeros of a determinant. We give the elementary sieve argument in the
appendix.

\begin{lemma}[Avoiding zeros]\label{sieve}
Fix integers \(s,k\ge1\). At each of at most \(t\) primes \(p>2k\)
let \(f_p\) be a nonzero polynomial in \(s\) variables over
\(\mathbb F_p\), of total degree at most \(k\). Every box of consecutive
integers with at least \((2+t)^{C_k}\) choices per coordinate contains
a point where none of the \(f_p\) vanish. The constant is effective.
\end{lemma}

Write \(Re_j=e_{-j}\) and \(u=e_0-\one/n\).
On \(\Lambda\) use the two commuting involutions
\[
 J(x,y)=(Ry,Rx),\qquad C(x,y)=(R\bar x,R\bar y).
\]
Indeed \(RSR=S^{-1}\) and conjugate places prescribe opposite powers.
For \(z=(x,y)\), put \((v,w)=(1+J)(1+C)z\). Then
\begin{equation}\label{sym}
 w=Rv=\bar v,\qquad (v,w)\in\Lambda .
\end{equation}
The operator norm of \(J\) in \eqref{weighted} is at most \(2\):
it replaces the scaled pair \((x,d)\) by \((R(x+\delta d),-Rd)\).
The operator \(C\) is an isometry.

\begin{lemma}\label{build}
There is a lift satisfying \eqref{structured} and \eqref{real} with
\[
 h(\gr A)\le r\log\lambda_s+O_n(\log(2+t)).
\]
\end{lemma}
\begin{proof}
Take independent vectors \(z_i\in\Lambda\) of lengths at most
\(\lambda_i\). Their integer span \(\Lambda'\) has index
\(D\le c_s\) by Hadamard and Minkowski. Denote by \(m\) the product
of the selected primes dividing \(D\) or at most \(4r\). Thus \(m\)
is bounded in terms of \(n\) alone.

At a prime \(p\), consider the determinant with columns
\begin{equation}\label{columns}
        \one,\ v,\ Sv,\ldots,S^{r-1}v .
\end{equation}
The product of its two reductions above \(p\) is a polynomial over
\(\mathbb F_p\) of degree at most \(2r\) on \(\Lambda/p\Lambda\).
It has a nonzero value. Indeed prescribe \(x\equiv u\) at both places
modulo their maximal ideals, using \(p\nmid n\), and choose \(y\)
by the Chinese remainder theorem. Then
\[
      v\equiv2(I+P_\vv^{-1})u\pmod{\vv}.
\]
The matrix \(I+P_\vv^{-1}\) is invertible because the shift has odd
order and \(p\ne2\). It commutes with \(S\), and the first \(r\)
translates of \(u\) form a basis of the zero-sum space. To see this,
project the first \(r\) coordinate vectors along the constant line.
This proves the assertion for both reductions, including identity shifts.

Fix a vector \(z_0\in\Lambda\) meeting these conditions at all \(p\mid m\)
by the same construction. Vary
\[
 z=z_0+m\sum_{i=1}^s k_i z_i,\qquad k_i\in\ZZ .
\]
At every remaining selected prime this parametrization is onto modulo
\(p\Lambda\) since \(p\nmid mD\). The determinant product is thus a
nonzero polynomial in the \(k_i\).

Choose a large positive real \(T\) and express
\(T(u,u)-z_0\) in the real basis \(mz_i\), using the same target at
both embeddings. Around each coefficient take an interval of
\(\lceil(2+t)^{C_{2r}}\rceil\) consecutive integers. Lemma~\ref{sieve}
gives a choice for which \eqref{columns} is invertible at all selected
places. The triangle inequality gives
\[
 \|z-T(u,u)\|_{\delta}\le B,\qquad
 B=2sm\lceil(2+t)^{C_{2r}}\rceil\lambda_s .
\]
Since the target is fixed by both involutions, at each real place
\[
       \|v-4Tu\|\le 6B,\qquad \|w-v\|\le 6\delta B .
\]

Let \(A\) send \eqref{columns} to the columns with \(w\) replacing
\(v\). The input matrix is invertible locally, so the integral
column congruences give \eqref{local} at full depth. The last cyclic
translate of each zero-sum column is minus the sum of the others,
hence \(AS=SA\). The identity \(RAR=A^{\mathsf T}\) holds for every
circulant matrix. Both \(RAR\) and \(\bar A\) send \(w\) to \(v\)
by \eqref{sym}. They fix \(\one\) and commute with \(S\), hence both
equal \(A^{-1}\).

To check the real precision, divide the last \(r\) columns of both matrices by \(4T\).
The limiting input matrix \([\one,u,\ldots,S^{r-1}u]\) has least
singular value \(1/\sqrt n\), since the Gram matrix of the last
columns is \(I_r-\one_r\one_r^{\mathsf T}/n\).
Taking \(T=10nB\) makes the input perturbation at most
\(6\sqrt r B/(4T)\) in operator norm. The inverse has norm at most
\(2\sqrt n\), and the scaled output differs from the scaled input by
at most \(6\sqrt r\delta B/(4T)\). This yields \eqref{real}.

Finally the original integral graph columns span a sublattice of
\(L_W\). Its covolume is \(\Delta^{n/2}\) times the product of the
two real column volumes, each \(O_n(T^r)\) by Hadamard.
The direction of inclusion gives the claimed upper bound. No integral
basis of the full graph over \(\OO\) is required.
\end{proof}

\section{From a shortest vector to the two estimates}
Put \(l=\min\{a,H/2\}\), so \(L+l=H\). For either infimum, the
three preceding lattice estimates give
\begin{equation}\label{bridge}
 r\max\{b,\log\lambda\}-O_n(F_n)
 \ \le h\le\
 r(H-\log\lambda)+O_n(F_n).
\end{equation}
In particular
\begin{equation}\label{certificate}
 |h-rL|\le r(l-\log\lambda)_++O_n(F_n).
\end{equation}
For \(b\ge a\) use the first lower bound in Lemma~\ref{lower}.
For \(b<a\) we have \(l=L\). Formula \eqref{certificate} applies
to any individual table. For rational \(\delta\) the squared length
is a rational positive definite quadratic form on an integer lattice,
so the extra term is computable by finite enumeration.

\subsection{Uniform bounds without approximation theory}
\begin{proof}[Proof of Theorem~\ref{effective}]
If \(y=x\) in a nonzero lattice pair, the full cycles force \(x\)
to be constant modulo each active prime power. The coordinate sum is
zero and \(n\) is a local unit. Hence \(x\in P\OO^n\). Otherwise \(y-x\) is a
nonzero vector in \(Q\OO^n\). A nonzero zero-sum vector has at least
two nonzero coordinates, and the sum of the two real squares of a
nonzero algebraic integer is at least two. Thus
\[
 \lambda\ge 2\min(P,Q/\delta),\qquad
 \lambda=2P\quad\text{if } Q/\delta\ge P .
\]
Indeed \(x=y=P(e_0-e_1)\) always gives length \(2P\).
For the largest pair of shifts choose its representative \(q\).
At one place of each prime in that group, \(y-S^qx\) vanishes to
the prescribed depth. A nonzero coordinate has absolute norm at least
\(P_*\), while both real values are at most three times the length.
If \(y=S^qx\) identically, the opposite places force
\(S^{2q}x=x\) modulo their powers. Since \(2q\) is a unit modulo
\(n\), every coordinate of \(x\) vanishes there by the zero-sum
condition. Again the norm of a nonzero coordinate is at least \(P_*\).
Thus \(\lambda\ge\sqrt{P_*}/3\). Insert both bounds into
\eqref{certificate}, using \(l-\min(a,b)=(a-b)_+/2\) and \(l\le H/2\).
\end{proof}

\subsection{Several shifts at a fixed set of primes}
We now recover the missing half of the logarithmic size in the balanced
range. Real precision enters Roth's inequality as approximation to
the target \(1\).

\begin{lemma}\label{roth}
Under the hypotheses of Theorem~\ref{main}, for every \(\eps>0\),
\[
      \log\lambda\ge\min\{a,H/(2+\eps)\}-O_{K,n,\PP,\eps}(1),
\]
where \(\PP\) is the fixed set of allowed primes.
\end{lemma}
\begin{proof}
There are finitely many subsets and choices of shifts, so fix both.
Take a nonzero pair of length \(T\). For a primitive \(n\)-th root
\(\zeta\), some \(1\le k<n\) gives Fourier coefficients
\[
     u'=\sum_j x_j\zeta^{kj},\qquad v'=\sum_j y_j\zeta^{kj}
\]
not both zero. This follows by Fourier inversion since both constant
coefficients vanish. In \(E=K(\zeta)\), of degree \(d\), these are
algebraic integers. At every embedding
\[
 \max(|u'|,|v'|)\le 2\sqrt n\,T,\qquad
 |v'-u'|\le\sqrt n\,\delta T .
\]
At each finite place \(w\mid\vv\mid p\) above a selected prime,
write \(\alpha_w=\zeta^{kq_\vv}\), with the signed shift at \(\vv\).
Then
\begin{equation}\label{fourier}
 \ord_w(v'-\alpha_w u')\ge d_p e(w/p).
\end{equation}
Here \(q_\vv\) is \(q_p\) or \(-q_p\) according to the place.
The two values above an active prime are distinct, even when \(k\)
is not a unit. Indeed \(2q_p\) is invertible modulo \(n\).
If \(u'=0\), norms in \eqref{fourier} give
\(\sqrt n\,\delta T\ge M\). We may assume \(u'\ne0\).

Put \(z=v'/u'\), and define
\[
 A_\infty=\frac1d\sum_{\sigma:E\to\mathbb C}
 \log\max(|\sigma u'|,|\sigma v'|),\qquad
 G=\frac1d\sum_{w\ {\rm finite}}
 \min(\ord_w u',\ord_w v')\log\Nm w .
\]
Here \(\Nm w\) is the residue field size. The absolute logarithmic
height of \(z\) is \(A_\infty-G\) by the product formula.
Use \(|t|_w=(\Nm w)^{-\ord_w t}\) at finite places.
Outside a finite set of \(z\), the many-place Roth theorem
\cite[Theorem 3.3]{Vojta} gives
\begin{equation}\label{rothformula}
 \frac1d\left(
 \sum_{w\mid M}\log^+\frac1{|z-\alpha_w|_w}
 +\sum_{\sigma:E\to\mathbb C}\log^+\frac1{|\sigma z-1|}
 \right)
 \le (2+\eps)(A_\infty-G).
\end{equation}
The embedding sum counts each complex place twice. We include all
targets in the exceptional set.

The finite part on the left is at least \(\log M-G\).
Indeed put $m_w=\min(\ord_w u',\ord_w v')$ and
$s_w=d_p e(w/p)$. If $m_w<s_w$, \eqref{fourier} and the unit
$\alpha_w$ force both valuations to be $m_w$. Thus
\[
 \log^+\frac1{|z-\alpha_w|_w}\ge
 (s_w-m_w)\log\Nm w .
\]
When $m_w\ge s_w$ the same inequality is automatic. Sum and use
$\sum_{w\mid p} e(w/p)\log\Nm w=d\log p$. The omitted places
contribute nonnegative terms to $G$.
For the infinite part, the inequality
\(\max(|u'|,|v'|)\le 2\max(|u'|,|v'-u'|)\) at every embedding
gives the lower bound
\(A_\infty-\log(2\sqrt n\,\delta T)\).
Combining these estimates yields
\[
 H\le (1+\eps)(A_\infty-G)+\log(2\sqrt n\,T)
 \le (2+\eps)\log(2\sqrt n\,T).
\]

It remains to check the exceptions, since a fixed quotient can occur
at arbitrarily large depth. For \(z=1\), all places above the active
primes have \(1-\alpha_w\ne0\). Taking norms of \(u'\) in
\eqref{fourier} gives \(T\gg P\). For any other fixed \(z\), both
places over each identity prime and at least one over each active
prime have \(z-\alpha_w\ne0\). At those places subtract the fixed
valuation of \(z-\alpha_w\) in \eqref{fourier}. Each split branch
has total local degree \(d/2\), so
\[
 |\Nm_{E/\QQ}u'|^{1/d}\gg Q\sqrt P .
\]
On the other hand \(v'-u'=(z-1)u'\) gives
\(|\Nm_{E/\QQ}u'|^{1/d}\ll_z\delta T\).
Thus \(T\gg Q\sqrt P/\delta\ge e^{H/2}\).
Only the depths and $\delta$ vary. The targets depend on the
chosen primes, the shifts modulo $n$ and $1\le k<n$. These give
finitely many Roth problems. Take the union of their exceptional
sets and the largest of the finitely many constants above.
This proves uniformity for a fixed prime set, without an effective
bound for that constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Lemma~\ref{roth} gives
\((l-\log\lambda)_+\le\eps H/(4+2\eps)+O_{K,n,\PP,\eps}(1)\).
Apply \eqref{certificate}, divide by \(H\), then let \(\eps\) tend to
zero. For instance, fix the primes and use only full cycles, all to depth
\(D\). Even with \(\delta=\exp(-\sqrt D)\), the least height in
either class is \(\frac r2 D\sum_{p\in\PP}\log p+o(D)\) when every
prime in \(\PP\) is used.
\end{proof}

\section{One matrix for each prime}\label{sec:separate}
Suppose each prime \(p\) in a finite list has its own matrix \(A_p\).
It performs the chosen full cycle and its inverse above \(p\), and
acts as the identity at every other prime on the list to the prescribed
depth. Can we choose these matrices to commute? How expensive is it
to leave all the other coordinates unchanged locally?

\begin{cor}\label{family}
Write \(M=\prod_p p^{d_p}\). If \(p^{2d_p}\le M/\delta\) for every
\(p\) on the list, there are commuting lifts satisfying
\eqref{real} and \eqref{structured} with
\[
 \log J(A_p)=2r\log\frac{M}{p^{d_p}\delta}+O_n(F_n)
 \quad\text{for every }p .
\]
Each individual lower bound holds up to \(O_n(1)\) for any orthogonal
lift, even without requiring commutation.
\end{cor}
\begin{proof}
For each \(p\) apply Theorem~\ref{effective} with \(P=p^{d_p}\)
and \(Q=M/P\). All the matrices are polynomials in \(S\), hence
commute. Use \eqref{den} and the first bound of Lemma~\ref{lower}.
\end{proof}

For example, list all split primes in \((X,2X]\), each to depth one,
with \(K,n,\delta\) fixed. The prime number theorem in arithmetic
progressions gives \(\log M\sim X/2\). Each matrix then needs
\(\log J(A_p)\sim rX\), uniformly in \(p\). The denominators occur
outside the entire list. Congruence conditions on one graph can thus
cost as much, to first order, as the conditions at all the other primes.

\paragraph{A different restriction on commutation.}
There is a reason to distinguish this construction from assigning
one rational plane rotation to each prime. In the next model, the prime occurs in a denominator and every
matrix moves only a plane.

\begin{prop}\label{planes}
For fixed \(K\) and \(d\), no pairwise commuting family
\(V_p\in\mathrm{SO}_d(\QQ)\), indexed by all sufficiently large split
primes of \(K\), satisfies
\[
 \operatorname{rank}(V_p-I)=2,\qquad
 \operatorname{tr}V_p-(d-2)=c_p/p^{h_p},
 \quad c_p\in\ZZ,\quad p\nmid c_p,\quad h_p\ge1
\]
with integer \(h_p\).
\end{prop}
\begin{proof}
Each moving plane \(\im(V_p-I)\) is rational. The trace on the
plane cannot be \(2\) or \(-2\), so the eigenvalues there are nonreal. Every commuting matrix preserves
that plane and acts there by a rotation, since a reflection would
invert the given rotation. If its action is nonidentity the moving
planes coincide by rank two. Otherwise they are perpendicular.

There are at most \(\lfloor d/2\rfloor\) planes. On each, the rational
centralizer of one such rotation is its imaginary quadratic field:
a vector and its image form a cyclic basis, so a commuting map is a
linear polynomial in the rotation. Every other nonreal rotation there
generates the same field. For the matrix at \(p\) the field is
\(\QQ(\sqrt{c_p^2-4p^{2h_p}})\), in which the odd prime \(p\)
splits because the radicand is a nonzero square modulo \(p\).
Take a common multiple of the absolute discriminants of all these
fields and of \(K\). Primes congruent to \(-1\) modulo that multiple
split in the real quadratic field and are inert in all the imaginary
ones, by the parity of the quadratic characters. Dirichlet's theorem
gives arbitrarily large such primes, a contradiction.
\end{proof}

\paragraph{Scope.}
The height formula concerns specified reductions. It does not recover
the arithmetic rule that chose the shifts, or imply cancellation in a
sum weighted by them. The remaining quantitative question is whether
one can control \eqref{certificate} effectively for mixed shifts when
\(a-b\) is large and no pair of shifts predominates.

\appendix
\section{Avoiding finitely many bad residues}
\begin{proof}[Proof of Lemma~\ref{sieve}]
Choose the coordinates one at a time. For a nonzero polynomial in
the remaining variables, write it as a polynomial in the later
variables with coefficients in the current variable. Preserve one
nonzero coefficient. This forbids at most \(k\) residues modulo
each \(p\). We show that an interval of polynomial length in \(2+t\)
suffices. We include details of the elementary Brun sieve used here
(compare \cite[Sections 2--3]{Ford}).

Let \(g_p\le k/p<1/2\) be the forbidden proportions. Put
\(z=(2+t)^C\) with \(C\) sufficiently large in terms of \(k\).
First sieve the primes up to \(z\), grouped in blocks
\[
             z^{2^{-j-1}}<p\le z^{2^{-j}},\qquad j=0,1,\ldots .
\]
There are \(O(1+\log\log z)\) nonempty blocks. In each,
\(\sum g_p\le B_k\) for an effective \(B_k\):
partial summation of Chebyshev's bound
\(\pi(x)\ll x/\log x\) over \((\sqrt y,y]\) suffices.
Consequently the block survival proportions \(V_j=\prod(1-g_p)\)
are at least \(e^{-2B_k}\), and
\(V=\prod V_j\gg_k(\log z)^{-C'_k}\).

At an integer let \(N_j\) count the failed tests in block \(j\) and
let \(I_j=\mathbf 1_{N_j=0}\). With \(m_j=2(m+j)\) set
\[
 U_j=\sum_{i=0}^{m_j}(-1)^i\binom{N_j}{i},\qquad
 E_j=\binom{N_j}{m_j+1}.
\]
Bonferroni's inequalities give \(0\le I_j\le U_j\le I_j+E_j\).
Telescoping gives the lower bound
\[
       \prod I_j\ \ge\ \prod U_j-\sum_j E_j\prod_{i\ne j}U_i .
\]
In the model of independent uniform residues at the primes,
\(\mathbb E E_j\le B_k^{m_j+1}/(m_j+1)!\).
Choose \(m=m(k)\) so that \(\sum_j\mathbb E E_j/V_j\le1/2\).
Independence across blocks gives the following expectation for
the right hand side.
\[
 \left(\prod_i\mathbb E U_i\right)
 \left(1-\sum_j\frac{\mathbb E E_j}{\mathbb E U_j}\right)
 \ge V/2,
\]
since \(\mathbb E U_j\ge V_j>0\) in both factors.

On expanding that side, each subset of primes occurs at most once:
the correction has exactly one block with \(m_j+1\) primes.
Each product \(d\) of the primes in a term satisfies
\(d\le z^{A_k}\), with \(A_k=\sum_{j\ge0}(m_j+1)2^{-j}\).
By the Chinese remainder theorem, the count on an interval of length
\(Y\) for this term differs from \(Y\) times its model probability by
at most \(k^{\omega(d)}\le d\), where \(\omega(d)\) counts distinct
prime factors. The total error is \(O(z^{2A_k})\).
The primes above \(z\) exclude at most \(kt(Y/z+1)\) further points.
Choosing \(C\) large enough makes \(kt/z\le V/8\) for all \(t\),
since \(V\) has the stated logarithmic lower bound. Now
\(Y\ge(2+t)^{C_k}\) with sufficiently large effective \(C_k\)
makes the remaining errors smaller than \(YV/4\). This proves the claim.
\end{proof}

\end{document}